\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
\fi
\usepackage{microtype,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={The block complexity of the digits of e},
 pdfsubject={Effective lower bounds at every length in every integer base}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\htlog}{\operatorname{ht}}
\newcommand{\V}{\mathcal V}
\newcommand{\A}{\mathcal A}

\newcommand{\dd}{\mathrm d}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries The block complexity of the digits of \(e\)\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Let \(p_b(n,e)\) count the distinct blocks of \(n\) consecutive digits
in the base-\(b\) expansion of \(e\). Barez's theorem gives \(p_b(n,e)/n\to\infty\)
outside a set of lengths of logarithmic density zero.
We remove the exceptional set and prove
\(p_b(n,e)>n\log\log n/100\,000\) for every integer base \(b\ge2\)
and every \(n\ge2\).
For each positive integer \(C\), we show that the first \(11Cn\) digits
already contain more than \(Cn\) distinct blocks of length \(n\) once
\(n\) exceeds an explicit bound depending only on \(C\).
We also prove an effective lower bound of order \(n\log\log n\)
for every real transcendental number algebraic over \(\Q(e)\).
\end{abstract}

\section{How many blocks must occur?}\label{sec:intro}

The first nine decimal digits after the point in \(e\) are
\[
                         7\,1828\,1828 .
\]
There are six places to read four digits. We see five different blocks,
since \(1828\) occurs twice. Reading on, we first complete the set of
all \(10\,000\) four-digit blocks at decimal place \(102\,127\).
The last to appear is \(1769\) (see \hyperref[sec:verification]{Verification}).
We expect every finite string to occur. How many different blocks
can we guarantee as the length grows?

For an integer \(b\ge2\) and a real number \(\xi\), write
\(p_b(n,\xi)\) for the number of distinct length-\(n\) blocks in the
base-\(b\) expansion of \(\xi-\floor{\xi}\). We allow overlaps and use
the expansion ending in zeros when there is a choice. Write
\(p_b(n,\xi;P)\) for the count using only blocks lying entirely in
the first \(P\) digits. All logarithms are natural.

The elementary Morse--Hedlund bound gives an irrational number
at least \(n+1\) blocks of length \(n\).
Indeed, start with one empty block. If the count ever fails to
increase, every block of that length has a unique next digit.
Following these successors on a finite set gives an eventually
periodic expansion. For \(e\), Adamczewski \cite[Corollary~2]{Adam}
proved that \(p_b(n,e)-n\) tends to infinity. He also asked whether
a finite automaton could generate the decimal digits
\cite[Remark~8]{Adam}.

Barez \cite[Theorem~1]{Barez} states a stronger result that rules
out such an automaton. For each fixed \(b\), the ratio
\(p_b(n,e)/n\) tends to infinity off a set \(D\) with
\(\sum_{n\le X,\,n\in D}1/n=o(\log X)\).
This leaves room for infinitely many exceptional lengths.
For example, the intervals between \(2^{2^j}\) and \(2^{2^j+1}\)
together have logarithmic density zero. Could the ratio fall below
a fixed bound at arbitrarily large, widely separated lengths?

\begin{theorem}\label{thm:e}
For all integers \(b,n\ge2\),
\[
                      p_b(n,e)>\frac{n\log\log n}{100\,000}.
\]
In particular, \(p_b(n,e)/n\to\infty\) with no exceptional lengths.
\end{theorem}

\begin{theorem}\label{thm:prefix}
For every positive integer \(C\) and every integer \(b\ge2\),
\begin{align}
 \log\log n\ge 96\,000 C &\implies p_b(n,e;32Cn)>Cn,
                                                        \label{eq:32}\\
 \log\log n\ge 10^8 C &\implies p_b(n,e;11Cn)>Cn.
                                                        \label{eq:11}
\end{align}
In \eqref{eq:32} we also allow real \(C\ge1\) with \(32C\) integral.
\end{theorem}

For example, when \(n\) is sufficiently large, more than \(100n\)
different blocks of length \(n\) occur among the first \(1100n\)
decimal digits. The two bounds record a tradeoff. A longer prefix
allows a smaller threshold. Both thresholds are far beyond computation.
The estimates leave a large gap from the expected \(b^n\) blocks.

To deduce Theorem~\ref{thm:e}, put \(X=\log\log n\). For
\(X<100\,000\) the elementary bound \(n+1\) suffices. Otherwise
take \(C=\ceil{X/3125}/32\), rounding \(X/100\,000\) up to a
multiple of \(1/32\). Then \(96\,000C\le0.96X+3000\le X\),
so \eqref{eq:32} gives \(p_b(n,e)>Cn\ge nX/100\,000\).

\subsection{Numbers algebraically related to \texorpdfstring{\(e\)}{e}}

How much does the argument depend on knowing exactly which number
the digits represent? For \(\sqrt e\), one can square a digit
approximation to get an approximation to \(e\). A polynomial
relation of higher degree may give several different possible
values of \(e\). We will be able to use the relation without
choosing between those values.

\begin{theorem}\label{thm:general}
Let \(\xi\) be real, transcendental over \(\Q\) and algebraic over
\(\Q(e)\). Put \(\theta=\xi-\floor{\xi}\) and choose an irreducible
\(P(Z,Y)\in\Q[Z,Y]\) with \(P(e,\theta)=0\). Write \(s=\deg_Y P\).
There is an effectively computable \(A_P>0\) such that for all
integers \(C\ge1\), \(b\ge2\),
\[
 \log\log n\ge A_P C\implies p_b(n,\xi;15sCn)>Cn .
\]
Consequently \(p_b(n,\xi)\gg_P n\log\log n\) for all sufficiently
large \(n\), uniformly in \(b\).
\end{theorem}

This includes \(e+1/e\), \(\sqrt{e+\sqrt2}\), and \(e^\rho\) for
each nonzero rational \(\rho\). Barez's Theorem~1 treats the last
family outside an exceptional set. His Corollary~4 gives the same
type of conclusion over a larger field generated by values of
broad \(E\)-functions \cite{Barez}. Our quantitative argument here
uses only the exponential.

For real algebraic irrationals, Adamczewski and Bugeaud
\cite[Theorem~1]{AB} proved divergence of the ratio at all lengths.
Goel \cite[Theorem~1.2]{Goel} obtains the larger lower bound of
order \(n(\log n)^{1/6}/(\log\log n)^{7/6}\) in that setting,
using the effective approximation results specified there.
Combining the qualitative result of Adamczewski and Bugeaud with
Theorem~\ref{thm:general} gives the following consequence.

\begin{corollary}\label{cor:indep}
If \(\xi\) is irrational and
\(\liminf_{n\to\infty}p_b(n,\xi)/n<\infty\) in some integer base,
then \(\xi\) and \(e\) are algebraically independent over \(\Q\).
\end{corollary}
\begin{proof}
The result of Adamczewski and Bugeaud makes \(\xi\) transcendental.
Since \(e\) is transcendental, a nonzero polynomial relation would
make \(\xi\) algebraic over \(\Q(e)\), contrary to
Theorem~\ref{thm:general}.
\end{proof}

\subsection{Using just one block length}\label{sec:plan}

Suppose that the first \(Kn\) digits contain at most \(Cn\)
different blocks of length \(n\), with \(K\) large compared with \(C\).
There must be many repeated blocks. One long repetition, however, can
account for many of them. Shifting a pair of matching windows one
place along such a repetition can give the same approximation
equation multiplied by \(b\). Counting matches alone gives little
control over the number of independent equations.

Our starting point is to keep the positions covered by the
\emph{first} occurrences of shorter blocks. In Section~\ref{sec:words}
we show that a text of length at most \(2Cn\) suffices to supply
every block of length \(\ceil{n/2}\) in the prefix. We can thus
assemble the whole prefix by copying from a short text. Cutting the
copies into pieces separates two costs, the digits needed to specify
the different pieces and the powers of \(b\) needed to place them.

For example, a piece with value \(y=(0.1828)_{10}\) contributes
\(10^{-1}y+10^{-5}y\) at its two displayed positions. In general,
write \(f\) for the sum of all the shifted pieces. We have
\[
                         |e-2-f|\le b^{-Kn}.
\]
Multiplying this approximation by products of the pieces and shifts
gives many linear forms with coefficients in \(\Q(e)\). We face
two difficulties.

\begin{itemize}
\item Different products can represent the same rational number,
or agree to the precision of the whole prefix. We first identify
small relations between products. After these identifications, we
count independent equations by introducing a formal variable \(Z\)
in place of \(e\). The coefficient of \(Z\) in \((Z-2-f)v\) is
the very product \(v\) we started with.
\item The full collection of products needs too large a common
denominator. We keep the products with small shifts and ask how
many equations on these products survive at each precision.
The average precision exceeds the cost of clearing denominators.
This forces an exact relation small enough that we should already
have identified it.
\end{itemize}

Chen \cite[Lemma~2.1]{Chen}, building on the finite graph of
Weaver \cite[\S3]{Weaver}, separates the values of pieces from
their shifts. We used periodic continuations for this purpose in
our earlier work on curve periods \cite[Appendix~A]{Curve}.
Here we bound the number of positions covered by first occurrences.
This lets us use ordinary finite strings throughout. The use of quotients to retain different orders
of approximation follows Long \cite[\S\S11.2--11.3]{Long}.
We work at a single finite length. The relations are selected by
two bounds, one for the error and one for the size of their
coefficients.

The arithmetic input is a quantitative version of the exponential
argument in Barez \cite[Lemmas~2 and~6]{Barez}. We state it in
Section~\ref{sec:arithstatement} and prove it in
Sections~\ref{sec:kernel}--\ref{sec:small}. The distinction between
a fixed matrix and a matrix changing with the digits is important.
The estimate must control the coefficients of the new relation
even when the old relations are expensive to write down.

\section{Copying a prefix from a short text}\label{sec:words}

Let \(w\) be a finite word of length \(P_0\), with positions
numbered from \(0\) to \(P_0-1\). Write \(q(n)\) for the number of
distinct length-\(n\) blocks in \(w\). For each different block of
length \(L\), mark the positions of its first occurrence. Let
\(U_L\) be the union of the marked positions. A priori this could
cost \(Lq(L)\) positions. The saving comes from the observation
that any window containing the first occurrence of a shorter
block must itself be a first occurrence.

\begin{lemma}\label{lem:first}
If some length-\(n\) block occurs at least twice and \(2L-1\le n\),
where \(L\ge1\), then
\[
                         |U_L|\le q(n)+2(L-1).
\]
Both boundary losses can occur simultaneously.
\end{lemma}

\begin{proof}
Choose a length-\(n\) window starting at \(s_0\) that has an
earlier copy. No first length-\(L\) occurrence starts in
\([s_0,s_0+n-L]\), since copying the whole window preserves the
offset of the shorter block. This divides the first occurrences
into two groups.

For an occurrence starting at \(i<s_0\), send each of its positions
\(z\) to \(z-L+1\), omitting the first \(L-1\) positions of \(w\).
For an occurrence starting at \(i>s_0+n-L\), send \(z\) to
\(z-(n-L)\), omitting the last \(L-1\) positions of \(w\).
In both cases the image lies in
\[
                              [i+L-n,i],
\]
since \(2L-1\le n\). It is a valid length-\(n\) start whose
window contains the whole first occurrence, hence is itself a
first start.

The left group covers positions at most \(s_0+L-2\), and the
right group covers positions at least \(s_0+n-L+1\). These sets
are disjoint. Within either group the translation depends only
on \(z\), even when several marked blocks overlap. The two sets
of images lie strictly to the left and strictly to the right of
\(s_0\), respectively. This gives the required injection.

For sharpness take \(w=0\,1^{5n}\,2\). There are three length-\(n\)
blocks. The first occurrences at length \(L\) cover the first
\(L+1\) and the last \(L\) positions, giving \(3+2(L-1)\).
\end{proof}

\subsection{Two kinds of reuse}

Keep the letters in \(U_L\) in their original order, deleting the
rest. Every length-\(L\) block still occurs contiguously in the
resulting text, since all positions of its first copy were kept.
It does no harm if the deletions also create new blocks.

We will copy an interval from this text by cutting it at grid
points a distance \(h\) apart. A piece of length \(h\) can then
be specified by its grid cell. There is another saving if the
step \(a\) used to describe shifts divides \(h\). For example,
cut the source interval \([3,29)\) at multiples of \(8\) and copy
it to position \(10\). Its pieces start at \(10,15,23,31\).
Modulo \(4\), all but the first start have the same remainder.

\begin{lemma}\label{lem:copy}
Under the hypotheses of Lemma~\ref{lem:first}, take positive
integers \(a\mid h\) and set \(J_0=\ceil{P_0/L}\). There is a
partition of \(w\) into \(m\) nonempty pieces of length at most
\(h\). If \(d\) is the number of different pieces and \(p\) the
number of different remainders of their starting positions
modulo \(a\), then
\begin{equation}\label{eq:copy}
 d\le\frac{q(n)+2(L-1)}h+2J_0,\qquad
 m\le\frac{P_0}h+2J_0,\qquad p\le 2J_0 .
\end{equation}
\end{lemma}
\begin{proof}
Partition \(w\) into successive blocks of length \(L\) with a
possible final shorter block. Copy each from the retained text.
For the last short block use the appropriate suffix of a copy
of the final length-\(L\) block. Cut each source interval at its
interior multiples of \(h\). Full cells in the text have at most
\(|U_L|/h\) possible positions, and full cells in the copies occur
at most \(P_0/h\) times. There are at most two end fragments per
block. This proves the first two bounds.

If the source starts at \(i\) and the copy at \(z\), the first
piece starts at \(z\). All others start at \(z-i+rh\) for integers
\(r\). Their common remainder modulo \(a\) gives the last bound.
\end{proof}

\section{The arithmetic estimate we will need}\label{sec:arithstatement}

For an integer polynomial matrix \(F\) let \(\htlog(F)\) be the
logarithm of the largest absolute coefficient, with a minimum of
zero. Use the same convention for integer vectors. We put
\(\log 0=-\infty\) when estimating individual entries.

Suppose that the rows of \(F(e)\) applied to an integer column
give outputs of size at most \(\exp(\beta_i T)\). Some outputs
may be large. A negative mean of the \(\beta_i\) says the product
of the side lengths of the corresponding box is small. We want
an exact integer relation whose size depends on the matrix,
even when the integer column is far larger than the matrix.

\begin{lemma}\label{lem:arith}
Let \(F(Z)\) be an \(R\)-by-\(R\) matrix over \(\Z[Z]\) with
nonzero determinant polynomial, entries of degree at most an integer \(D\ge1\), and
\(\htlog(F)\le B_0\) with \(B_0\ge1\). Let the \(\beta_i\) be
multiples of \(1/1024\) in \([-395/1024,629/1024]\) with mean
at most \(-1/128\). Put \(U=513DR\). There is a nonzero
\(c\in\Z^R\) with
\[
                             \htlog(c)\le U^{20}B_0
\]
such that \(c^{\mathsf T}z=0\) whenever
\begin{equation}\label{eq:box}
 T\ge B_0\exp(U^{16}),\quad z\in\Z^R,\quad
 \norm{z}\le\exp(629T/1024),\quad
 |(F(e)z)_i|\le\exp(\beta_iT)\quad(1\le i\le R).
\end{equation}
\end{lemma}

The particular fractions allow for rounding. The important feature
is the linear dependence on \(B_0\) in both bounds. If each new
relation squared the previous logarithmic height, even a finite
iteration could cost an extra exponential. Sections~\ref{sec:products}--\ref{sec:rows} deduce
Theorem~\ref{thm:prefix} from the lemma, and
Section~\ref{sec:general} treats the polynomial relation.

\section{From digits to products}\label{sec:products}

Suppose one of \eqref{eq:32} and \eqref{eq:11} fails. Let \(K\)
be \(32C\) or \(11C\) accordingly, and take \(w\) to be the first
\(Kn\) digits of \(e\). Since \(Kn-n+1>Cn\), some length-\(n\)
block repeats. We apply Lemma~\ref{lem:copy} to this word.

\subsection{The piece lengths and the shifts}

We want small pieces so their values have small denominators.
But making the pieces shorter increases the number of different
pieces. We choose their maximum length \(h\) close to \(n/S\),
with \(S\) fixed. The spacing \(a\) for shifts can be much smaller
because the number of remainders in \eqref{eq:copy} is independent
of \(a\). Set
\begin{equation}\label{eq:grid}
 M=3\cdot 2^{21}S,\qquad a=\ceil{n/M},\qquad h=(M/S)a,\qquad
 W=KM,\qquad B=W/3.
\end{equation}
Here \(W\) shifts by \(a\) digits cover the whole prefix.
We will clear denominators only on products using the first
\(B\) powers of the shift. Taking more powers could give more
independent products, at the cost of a larger denominator.
The two choices are as follows. The last three columns give
upper bounds, and \(d,m,p\) have the meanings of Lemma~\ref{lem:copy}.
\[
\begin{array}{c|cc|rrr}
  K & L & S & d/C & m/C & p/C\\ \hline
  32C & \ceil{n/2}   &136      &400       &4480         &128\\
  11C & \ceil{n/250} &800\,000 &811\,900  &8\,805\,500  &5500
\end{array}
\]
Indeed the assumed lower bounds on \(n\) give \(n\ge1000M\),
so \(n/S\le h\le1.001n/S\). With \(L=\ceil{n/g}\) we have
\(J_0\le gK\) and \(Cn+2(L-1)\le(1+2/g)Cn\), since \(C\ge1\).
Thus \eqref{eq:copy} gives
\[
 d\le(1+2/g)SC+2gK,\qquad m\le KS+2gK,\qquad p\le 2gK.
\]
This gives the table and in particular \(m\le W\).

Interpret a piece as a base-\(b\) fraction with that string of digits
followed by zeros. Call the values of the \(d\) types \(y_1,\ldots,y_d\).
For each remainder \(r\) that occurs put \(x_r=b^{-r}\).
Write the start of piece \(i\) as \(a u_i+r_i\) with
\(0\le r_i<a\), and its type as \(\rho(i)\). Set
\begin{equation}\label{eq:eval}
 t=b^{-a},\qquad
 f=\sum_{i=1}^m t^{u_i}x_{r_i}y_{\rho(i)},\qquad T=Kn\log b .
\end{equation}
There is a letter \(x_0\) of value \(1\) if the remainder is zero.
Each \(u_i<W\). The value of \(f\) is the prefix with a zero tail,
so
\begin{equation}\label{eq:tiny}
                     |e-2-f|\le e^{-T},\qquad t^W\le e^{-T}.
\end{equation}

\subsection{How large a set of products can we afford?}

From now on we use \(t,x_r,y_i\) as formal variables, writing
\(\ev\) for evaluation at the values just specified. In particular,
different words such as \(18\) and \(180\) have separate labels
even if their fractions coincide. Consider the rational vector
space \(\V\) with basis
\begin{equation}\label{eq:mon}
 t^u y^\alpha x^\gamma,\qquad
 0\le u<W,\quad |\alpha|\le j=3d,\quad |\gamma|\le k=1000p .
\end{equation}
Here \(y^\alpha=\prod_i y_i^{\alpha_i}\) and
\(|\alpha|=\sum_i\alpha_i\), and likewise for \(x\).
A product in this space is used only within the two total degree
bounds. We discard terms divisible by \(t^W\). By
\eqref{eq:tiny} this costs at most \(e^{-T}\) times the sum of
their absolute coefficients on evaluation. In particular, for
a monomial \(v\) with both total degrees below their bounds,
\begin{equation}\label{eq:one}
       |\ev((e-2-f)v\bmod t^W)|\le(m+1)e^{-T}.
\end{equation}

There is a reason to use different degree bounds for the two lists.
The \(y_i\) cost up to \(h\) digits each. Taking \(j=3d\) will
let us multiply by \(f\) while retaining at least three quarters
of the dimension in those variables. The \(x_r\) cost at most
\(a\) digits each, with \(a\) much smaller than \(h\). We can
afford \(k=1000p\) to make the corresponding loss very small.

The dimension \(N\) and a common denominator \(G\) for the
monomials with \(u<B\) satisfy
\begin{align}
 N&=W\binom{j+d}{d}\binom{k+p}{p},
       &\log N&\le\log W+2.27d+8p,                              \label{eq:size}\\
 G&=b^{hj+a(k+B)},
       &\frac{\log G}T&\le1.001\left(\frac{3d}{SK}+\frac13+
                                            \frac{1000p}{KM}\right).
                                                               \label{eq:den}
\end{align}
For \eqref{eq:size}, the term of degree \(d\) in
\((1+x)^{4d}\) at \(x=1/3\) gives
\(\binom{4d}d\le(256/27)^d<e^{2.27d}\).
Also \(\binom{1001p}p\le(1001e)^p<e^{8p}\).
The denominators of the \(y_i\) all divide \(b^h\) and those of the
\(x_r\) all divide \(b^a\), which proves \eqref{eq:den}. This is
why we used a common grid for the shifts. The degree cost of the
\(x_r\) depends on \(p\), even though the error in \eqref{eq:one}
still counts all \(m\) occurrences.

Since \(W/C\) is fixed in each row and \(\log C\le C-1\),
substitution gives the following upper bounds.
\[
\begin{array}{c|rrrr}
 K & \log G/T & \log W/C & \log N/C &49\log N/C\\ \hline
 32C &0.610 &25 &1957       &95\,893\\
 11C &0.611 &35 &1\,887\,048&92\,465\,352
\end{array}
\]
In particular the hypotheses of Theorem~\ref{thm:prefix} give
\begin{equation}\label{eq:budget}
              \log G<0.611T,\qquad T\ge n\ge \exp(N^{49}).
\end{equation}
The second inequality will pay for the coefficient sizes in the
elimination. The first says that after clearing denominators we need
an average accuracy better than \(0.611T\) on the logarithmic scale.
We next prove that we can obtain more than \(0.623T\).

\section{Which products can be distinguished?}\label{sec:relations}

It would be convenient if all the evaluated products were linearly
independent over \(\Q\). They are rational numbers, so even two
nonzero values are dependent. We need only distinguish products
up to relations of controlled size. We also want to ignore any
combination already as small as the error in the prefix.

\subsection{Leaving room for one more relation}

For \(i=0,\ldots,N+1\), let \(H_i=N^{64i}\). Let \(I_i\) be the
rational span in \(\V\) of all integer coefficient vectors \(v\)
satisfying
\[
             \htlog(v)\le H_i,\qquad |\ev(v)|\le\exp(H_i-T).
\]
Multiples of a generator can of course violate both bounds.
We will always use a basis chosen from the generators when size
matters. Since \(N+1\) strict dimension increases are impossible,
there is an \(i\le N\) with
\begin{equation}\label{eq:plateau}
                I_i=I_{i+1}=I,\qquad H=H_i .
\end{equation}
We work in \(\V/I\). Any new exact relation of logarithmic height
at most \(N^{64}H\) already belongs to \(I\). This is the slack
we need when we combine relations or apply Lemma~\ref{lem:arith}.

Here is the elementary size estimate used throughout the proof.
For a matrix with at most \(N\) rows, with entries in \(\Z[Z]\)
of degree at most one and coefficient size at most \(e^H+N+3\),
a basis of its kernel over \(\Q(Z)\) can be chosen with polynomial
entries of degree at most \(N\) and logarithmic height at most
\(N^2H\). Their values at \(e\) have logarithmic size at most
\(2N^2H\). Indeed, choose pivot columns and rows giving a nonzero
minor of maximal rank. For each free column solve on these rows
and clear that one determinant. The sum of the absolute
coefficients of each minor is at most
\[
                      N!\big(2(e^H+N+3)\big)^N .
\]
This proves the bounds since \(N\ge100\) and \(H\ge1\).
The constant-matrix version also gives integral kernel bases
over \(\Q\).

First, \(1\notin I\). Otherwise the same pivot calculation expresses
a nonzero integer multiple of \(1\) as an integral combination of
our generators with multipliers of log size at most \(N^2H\).
Evaluating gives an absolute value at most
\(\exp(2N^2H-T)<1\) by \eqref{eq:budget} and \(H\le N^{64N}\).

Second, the relations remain relations after every multiplication
allowed by the caps. To see this for a smaller pair of degree bounds
\(j'\le j,\ k'\le k\), let \(\V_{j',k'}\) be the corresponding
subspace with all \(t\)-powers below \(W\). Solve for combinations
of the chosen basis of \(I\) vanishing outside this rectangle of
degrees. The constant-matrix estimate gives a basis of
\(I\cap\V_{j',k'}\) with integral multipliers of log size at most
\(N^2H\). Multiply each resulting vector by a letter allowed by
the bounds of \(\V\). Its coefficients have logarithmic size at
most \(3N^2H\), and its evaluation is bounded by
\(\exp(3N^2H-T)\), including the discarded terms for multiplication
by \(t\). Indeed the unmultiplied combination has at most \(N\)
summands, and each of at most \(N\) discarded monomials has
coefficient size at most \(\exp(2N^2H)\).
Thus the products belong to \(I_{i+1}=I\), and linearity gives the
assertion on the entire intersection. Taking the original pair
\(j,k\) shows in particular that multiplication by \(t\) acts on
all of \(\V/I\).

\subsection{The cost of reserving one degree}\label{sec:ratio}

For \(0\le s\le W\), let \(h_s\) be the dimension spanned in
\(\V/I\) by the monomials of \(t\)-degree below \(s\).
Let \(h'_s\) be the corresponding dimension after reducing both
total degree caps by one. These are the products by which we
may multiply \(f\). We claim
\begin{equation}\label{eq:ratio}
        h'_s\ge \frac{j}{j+d}\frac{k}{k+p}\,h_s
              =\frac34\frac{1000}{1001}h_s\ge (1-0.251)h_s .
\end{equation}

To lower just the \(y\)-cap, list the monomials in increasing
total \(y\)-degree, then lexicographically in their \(y\)-exponents,
then in a fixed order of the other labels. Keep a monomial if its
image is independent of earlier images. Every immediate \(y\)-divisor
of a kept monomial is kept. Otherwise an earlier dependence would
persist after multiplication by the removed letter, by the closure
just proved. The order is preserved under this multiplication,
and all terms stay within the caps.

Let \(a_l\) count the kept labels of \(y\)-degree \(l\). Each such
label sends weight \(\alpha_i\) to its predecessor obtained by
removing \(y_i\) when \(\alpha_i>0\). A predecessor of degree
\(l-1\) receives at most \(l-1+d\), since the weights of its
possible successors are \(\alpha_i+1\) in terms of its own
exponents. Consequently
\[
            l a_l\le(l-1+d)a_{l-1},\qquad
            j a_j\le d\sum_{l<j}a_l ,
\]
where the second inequality follows by summing the first.
This gives the factor \(j/(j+d)\). Repeat with the \(x\)-letters
inside the reduced \(y\)-cap to get the second factor.

\subsection{How quickly the shift dimension grows}

Let \(\A\) be the span of the monomial images with \(t\)-degree
below \(B=W/3\). Write \(R=h_B=\dim\A\), which is positive since
\(1\notin I\). The successive increments of \(h_s\) are
nonincreasing. Indeed multiplication by \(t\) takes the space of
new classes at degree \(s-1\) onto the space of new classes at
degree \(s\), in each case modulo the lower degrees.
Interpolate \(h_s\) linearly. Concavity and \(h_0=0\) imply
\begin{equation}\label{eq:concave}
 \frac1W\sum_{s=1}^W h_s
       \le h_{(W+1)/2}\le\frac{W+1}{2B}R\le1.501R .
\end{equation}
The final inequality uses \(W\ge10\,000\).
It is the average here that makes a short prefix possible.
At the highest precision alone we would have only \(h_W\le3R\).

\section{Independent equations at several precisions}\label{sec:rows}

Choose monomials \(v_1,\ldots,v_R\) of \(t\)-degree below \(B\)
whose images form a basis of \(\A\). Use these actual monomials
whenever we evaluate, and put
\(v=(\ev(v_1),\ldots,\ev(v_R))^{\mathsf T}\).
At level \(s\) we allow errors of order \(\exp(-sT/W)\), apart
from coefficient costs. In particular we can ignore every monomial
whose \(t\)-degree is at least \(s\).

\subsection{Equations available at one level}

Work over \(\Q(Z)\), with \(Z\) an indeterminate. Call a row
\(F=(F_1,\ldots,F_R)\) available at level \(s\) if
\begin{equation}\label{eq:rows}
 \sum_{\ell=1}^R F_\ell(Z)v_\ell
     =(Z-2-f)P_1(Z)+Q_s(Z)+\sum_\lambda c_\lambda(Z) I_\lambda
                                                \pmod {t^W}.
\end{equation}
Here \(I_\lambda\) are the chosen generators forming a basis of
\(I\), \(P_1\) uses monomials with the two reduced caps,
and \(Q_s\) uses monomials in \(\V\) of \(t\)-degree at least
\(s\). The coefficients in this identity are rational functions
of \(Z\). We will clear their denominators before evaluation.

The dimension \(h_s\) counts independent products of \(t\)-degree
below \(s\) in \(\V/I\). Discarding the higher degrees can lower
this count even among the products we keep.
For example, if \(a\) is even and the remainder \(a/2\) occurs,
then \(x_{a/2}^2=t\) on evaluation. This relation belongs to \(I\).
At level one we therefore lose \(x_{a/2}^2\), even though its
\(t\)-degree is zero. Indeed \(t\) itself is nonzero in \(\V/I\)
by the minor estimate for \(1\), since \(a\log b\le1.001T/W\).

We claim that the available rows have codimension at most
\(h_s-h'_s\) in \(\Q(Z)^R\). Quotient \(\V/I\) by the span of
the monomial images of \(t\)-degree at least \(s\).
The products of lower \(t\)-degree now span the whole quotient.
Those with both caps lowered span a subspace of codimension at most
\(h_s-h'_s\), since projecting both spaces by the same map can
only decrease their relative codimension.

Choose monomials \(w_i\) representing a basis of that subspace.
In the further quotient, extended to \(\Q(Z)\), the columns
\[
                             (Z-2-f)w_i
\]
are independent. In rational coordinates the coefficient of
\(Z\) in each column is the image of \(w_i\). Choose a square
minor of these leading columns with nonzero determinant. The same
minor of the displayed columns has this determinant as its leading
coefficient. We multiply the chosen representatives only, so no
multiplication on the further quotient is needed.

The span of the resulting columns therefore has codimension at
most \(h_s-h'_s\). Its preimage under the map sending a row \(F\)
to the image of \(\sum F_\ell v_\ell\) has at most this codimension
and satisfies \eqref{eq:rows}. In particular all rows in the kernel
of that map count. This proves the claim.

\subsection{Choosing the rows without accumulating denominators}

The available spaces grow as \(s\) decreases. Start at \(W\)
and descend to zero, extending the rows already kept to a basis
at each level. At zero all rows are available. We obtain \(R\)
independent rows with levels \(s_1,\ldots,s_R\).
The number selected at levels \emph{at least} \(s\) equals the
dimension available at \(s\). Summing these counts and using
\eqref{eq:ratio} and \eqref{eq:concave} gives
\begin{equation}\label{eq:mean}
 \frac1{WR}\sum_{\ell=1}^R s_\ell
 \ge 1-\frac{0.251}{WR}\sum_{s=1}^W h_s
 \ge 1-0.251\cdot1.501=0.623249 .
\end{equation}
Keeping only the rows at \(W\) would give a lower bound of
\(1-3\cdot0.251=0.247\) by this argument, far below the cost
in \eqref{eq:budget}.

At each level solve \eqref{eq:rows} afresh by the minor construction
of Section~\ref{sec:relations}. The projected solutions span the
available space, so we can extend the previous list by selecting
among them. No new linear combinations of the previously selected
rows are needed. There are \(N\) scalar equations. The columns
are signed coordinate vectors, generators \(I_\lambda\), or
monomial multiples of \(Z-2-f\). Their coefficient sizes are
bounded by \(e^H+N+3\) since \(m\le N\).

Thus the square matrix \(F(Z)\) of selected rows is integral
polynomial with nonzero determinant and
\begin{equation}\label{eq:matrix}
  \deg F\le N,\qquad \htlog(F)\le N^2H,\qquad
  |(F(e)v)_\ell|\le\exp(3N^2H-s_\ell T/W).
\end{equation}
For the last bound, the coefficients on the right of
\eqref{eq:rows} have absolute value at most \(\exp(2N^2H)\)
at \(Z=e\). Each of the three sums uses at most \(N\) terms.
For \(P_1\) use \eqref{eq:one}. For \(Q_s\) use
\(t^s\le\exp(-sT/W)\), and for \(I_\lambda\) use
\(|\ev(I_\lambda)|\le\exp(H-T)\).

\subsection{The contradiction}

Set \(z=Gv\). It is an integer column with
\(\norm z\le G<\exp(0.611T)\). Round the accuracy down in
multiples of \(1/1024\) and set
\[
                    \beta_\ell=
       \frac{629-\floor{1024s_\ell/W}}{1024}.
\]
By \eqref{eq:mean} the mean of these exponents is at most
\(630/1024-0.623249=-64117/8000000<-1/128\).
Since \(629/1024-0.611>0.003\), the bound
\(T\ge1000N^2H\) suffices for \eqref{eq:matrix} to give
\(|(F(e)z)_\ell|\le\exp(\beta_\ell T)\).

Apply Lemma~\ref{lem:arith} with \(D=N,\ B_0=N^2H\).
We have \(U=513NR\le N^3\), and all the size requirements follow
from
\[
 T\ge\exp(N^{49})\ge N^{64N+2}\exp(N^{48})
                      \ge B_0\exp(U^{16}).
\]
The middle inequality follows on taking logarithms, since \(N\)
is greater than \(10\,000\). The lemma supplies \(c\ne0\) with
\(c^{\mathsf T}z=0\) and
\(\htlog(c)\le U^{20}B_0\le N^{62}H\).
After division by \(G\), the vector \(\sum c_\ell v_\ell\)
evaluates to zero. Its logarithmic height is at most \(H_{i+1}\).
It therefore belongs to \(I_{i+1}=I\), contradicting independence
of the images of the \(v_\ell\). This proves
Theorem~\ref{thm:prefix} subject to Lemma~\ref{lem:arith}.

\section{Polynomial relations with \texorpdfstring{\(e\)}{e}}\label{sec:general}

We prove Theorem~\ref{thm:general}. Keep its notation and clear the
denominators of \(P\). Both variables occur in \(P\), since
\(\theta\) and \(e\) are transcendental. The approximation to the
prefix now gives \(|\theta-\ev(f)|\le e^{-T}\), hence
\[
                     |P(e,\ev(f))|\le c_P e^{-T}
\]
by bounding the derivative in \(Y\) on \([0,1]\).

The issue is independence. For instance, if
\(\theta=1/(1+\sqrt e)\) we have
\(P(Z,Y)=ZY^2-(1-Y)^2\). The coefficient of \(Z\) after substitution
is \(f^2\). Multiplication by this element might have a kernel.
Factoring in \(Y\) instead gives linear factors involving
\(1/(1\pm\sqrt Z)\), each transcendental over \(\Q\).
We will estimate how much of the target space each factor
misses. These losses add when we compose the maps, and their
sum can be bounded at every precision.

\subsection{Allowing room for the polynomial}

Fix an integer \(C\ge1\) and suppose there are at most \(Cn\)
different length-\(n\) blocks in the first \(Kn\) digits of \(\xi\).
Use \eqref{eq:grid} and \eqref{eq:eval}, this time with
\[
 K=15sC,\quad S=800\,000s,\quad L=\ceil{n/250},\quad
                     j=4sd,\quad k=1000sp .
\]
We need \(s\) spare degrees in each list to multiply by \(f^s\).
Scaling the caps by \(s\) keeps the resulting loss of dimension small.
For \(n\ge1000M\), the count in Section~\ref{sec:products}
gives
\[
 d\le 1.008SC+500K=813\,900sC,\qquad
 p\le500K,\qquad m\le KS+500K\le W .
\]
Thus the dimension formula in \eqref{eq:size} gives
\(N\le\exp(O_P(C))\), using \(\binom{u}{v}\le2^u\).
The denominator \(G=b^{hj+a(k+B)}\) satisfies
\[
 \frac{\log G}{T}
 \le 1.001\left(\frac{4sd}{SK}+\frac13+\frac{1000sp}{KM}\right)
 <0.606 .
\]
Here \(4sd/(SK)\le 4\cdot813\,900/(15\cdot800\,000)\)
and \(1000sp/(KM)\le500\,000s/M\).

Use Section~\ref{sec:relations} with \(H_i=N^{ci}\) for an
effective integer \(c\ge64\) depending only on \(P\), chosen below.
For \(0\le i\le s\) let \(D_i\) be the span in \(\V/I\) of the
monomials with caps \(j-s+i,k-s+i\) and all shifts below \(W\).
Fix a precision level \(\ell\), and write \(r_i\) for the dimension
of the span in \(D_i\) using only shifts below \(\ell\). Thus
\(r_s=h_\ell\). Applying the count in Section~\ref{sec:ratio}
one degree at a time gives
\[
 r_0\ge r_s\prod_{a'=0}^{s-1}
        \frac{j-a'}{j-a'+d}\frac{k-a'}{k-a'+p}
       \ge \frac34\frac{999}{1000}\,r_s .
\]
Indeed, cancelling factorials gives the first product as
\[
 \prod_{a'=0}^{s-1}\frac{j-a'}{j-a'+d}
 =\prod_{u=1}^d\left(1-\frac{s}{j+u}\right)
 \ge1-\frac{sd}{j+1}\ge\frac34 .
\]
The other product is at least \(1-sp/(k+1)\ge999/1000\).

\subsection{Factoring only for the rank calculation}

At level \(\ell\) we may discard every monomial of shift degree
at least \(\ell\). At each stage of the multiplication we discard
only those monomials allowed by the current caps. The resulting
spaces are
\[
                         E_i=D_i/t^\ell D_i .
\]
Indeed \(D_i\) is stable under \(t\), and its high shifts span
exactly \(t^\ell D_i\). Inclusion and multiplication by \(f\)
from \(D_{i-1}\) to \(D_i\) commute with \(t\) by the closure in
Section~\ref{sec:relations}. They therefore induce rational maps
\[
                   J_i,A_i:E_{i-1}\longrightarrow E_i .
\]
The larger caps may give a new high-shift representation of
an old class, so \(J_i\) can have a kernel. For example, work modulo
\(t^2\) with \(\ell=1\) and look at the inclusion
\[
              \Span\{1,t,tu\}\ \subset\ \Span\{1,t,u,tu\}.
\]
In the smaller space \(tu\) survives on taking the quotient by
\(t\) times that space. In the larger one it disappears because
\(u\) is now available. The new class of \(u\) is missing from
the image. In general we need to bound only this last loss.
We have
\[
              \dim E_i-\operatorname{rank}J_i\le r_i-r_{i-1}.
\]
In fact the low-shift span in \(D_i\) maps onto \(E_i\), and its
subspace with the preceding caps maps onto the image of \(J_i\).

Now factor \(P(Z,Y)=c_0(Z)\prod_{i=1}^s(Y-\lambda_i)\) over
an algebraic closure of \(\Q(Z)\). Each \(\lambda_i\) is
transcendental over \(\Q\). Otherwise, expanding \(P\) in powers
of \(Z\) would show that the rational minimal polynomial of
\(\lambda_i\) divides every coefficient in \(\Q[Y]\), contradicting
irreducibility and positive \(Z\)-degree. Hence
\[
        \operatorname{rank}(A_i-\lambda_i J_i)
                           \ge\operatorname{rank}J_i .
\]
Indeed a nonzero minor of \(J_i\) of maximal size gives a minor
of \(A_i-XJ_i\) with nonzero leading coefficient. This polynomial
with rational coefficients cannot vanish at \(\lambda_i\).

The codimension of the final image is at most the sum of the
codimensions lost at each step.
Indeed, for \(U\xrightarrow{A} V\xrightarrow{B} W'\), the map
\(B\) takes \(V/AU\) onto \(BV/BAU\). Thus the loss inside \(BV\)
is at most the loss inside \(V\).

Composing the factors and scaling by \(c_0(Z)\) gives
multiplication by \(P(Z,f)\) from \(E_0\) to \(E_s\). Its image
has codimension at most
\[
            \sum_{i=1}^s(r_i-r_{i-1})
                    =r_s-r_0\le0.251h_\ell .
\]
This rank bound holds over \(\Q(Z)\) since extending the field
preserves rank. Taking the preimage under the map from rows to
\(E_s\) gives the same bound on the codimension of available rows
in \eqref{eq:rows}, with \(P(Z,f)\) in place of \(Z-2-f\) and the
multiplier caps lowered by \(s\). Thus the mean precision bound
\eqref{eq:mean} holds unchanged.

\subsection{Effectivity}

Use \(P\) itself in the linear systems. The roots \(\lambda_i\)
never enter a height estimate. Put \(d_0=\deg_Z P\) and let
\(\|P\|_1\) be its coefficient sum in absolute value.
A column from \(P(Z,f)\) has degree at most \(d_0\) and
coefficient sum at most \(\|P\|_1(1+m)^s\). The discarded terms
on evaluation at \(e\) cost at most
\(e^{d_0}\|P\|_1(1+m)^s e^{-T}\) per column. Thus the same
determinant calculation gives
\[
 \deg F\le d_0N,\qquad
 \htlog(F)\le c_1(P) N^2 H,\qquad
 \log|(F(e)v)_\ell|\le c_1(P)N^2H-s_\ell T/W .
\]
Here and below constants depending on \(P\) can be computed
using the displayed bounds, \(m\le N\) and \(N!\le N^N\).
In particular none depends on the exponent \(c\) used to
define \(H_i\).

Lemma~\ref{lem:arith} now needs
\(T\ge H\exp(c_2(P) N^{32})\) as a sufficient condition, since
\(U\le513d_0N^2\). The resulting exact relation has logarithmic
height at most \(c_3(P)N^{42}H\). Choose \(c\ge64\) with
\(100^{c-42}\ge c_3(P)\). As \(H\le N^{cN}\), a sufficiently
large effective \(A_P\) makes \(n\ge\exp(\exp(A_PC))\) sufficient
for all these bounds. The same contradiction proves
Theorem~\ref{thm:general}.

\section{Finding a fixed subspace by Pad\'e approximation}\label{sec:kernel}

We now prove Lemma~\ref{lem:arith}. The data are a polynomial
matrix \(F\), a column of integers \(z\), and the bounds
\eqref{eq:box} at the point \(e\). In these two sections \(M\)
will denote the order used for approximation, independently of
the earlier choice of grid.

We follow the polynomial lift of Barez \cite[Lemma~6]{Barez}
and his weighted exponential Pad\'e construction
\cite[Lemma~2]{Barez}. For a fixed matrix, one can choose a
favorable subspace and work in a basis of it. Here even the cost
of writing down such a basis needs a bound. We use the full space
of solutions of a system of vanishing conditions at two different
orders. A small order gives a vector of controlled height. A much
larger order supplies enough small linear forms to prove that this
particular vector gives an exact relation.

\subsection{Replacing polynomial entries by exponential scalings}

Let \(J=512D\). Repeat the integer column \(z\) in \(J+D\)
blocks to make a column \(z_*\) of length \(U=513DR\).
Let \(\Lambda\) have diagonal entries \(-j\) in block \(j\),
\(0\le j<J+D\). Thus the \(j\)-th block \(Y_j\) of
\(\exp(-\Lambda)z_*\) is \(e^j z\).
Writing \(F(Z)=\sum_{d=0}^D F_d Z^d\), use the \(JR\) rows
corresponding to the outputs
\[
             \sum_{d=0}^D F_dY_{j+d}=e^j F(e)z,
                        \qquad 0\le j<J .
\]
Before scaling, the coefficient rows on the blocks are independent.
A dependence would be a polynomial row \(r(Z)\) of degree less
than \(J\) with \(r(Z)F(Z)=0\). Complete them with coordinate
rows to an invertible integral matrix \(C_0\) of order \(U\).
Put \(A=C_0\exp(-\Lambda)\).

Use \(\beta_i\) also for the lifted list of exponents. Each original
exponent occurs \(J\) times and the \(DR\) new exponents are
\(629/1024\). By \eqref{eq:box},
\begin{equation}\label{eq:lift}
 |(Az_*)_i|\le\exp(\beta_iT+U),\qquad
 \frac1U\sum_i\beta_i\le\frac{-4+629/1024}{513}<-1/160 .
\end{equation}
The extra copies make the loss from completing the matrix small.

To find integer columns orthogonal to \(z_*\), pass to the inverse
transpose. Define
\[
 G_0=(\det C_0)C_0^{-\mathsf T},\qquad
 \Psi(w)=G_0\exp(w\Lambda).
\]
The matrix \(G_0\) is integral and
\(\htlog(G_0)\le U(B_0+\log U)\le U^2B_0\).
For \(y\in\Z^U\),
\begin{equation}\label{eq:pair}
           z_*^{\mathsf T}y
           =\frac{(Az_*)^{\mathsf T}\Psi(1)y}{\det C_0}.
\end{equation}
If the components of \(\Psi(1)y\) are bounded by
\(\exp((-\beta_i-1/1024)T)\), this integer has modulus less than
one. We will find enough such \(y\) to span a fixed rational
subspace containing a nonzero vector supported on a single block.
It is this last property that gives a genuine relation on \(z\).
For example, a vector merely subtracting one copy of \(z\) from
another would give no information.

\subsection{Which subspace should the small vectors span?}

Call a rational subspace \(S\) of \(\Q^U\) \emph{split} if it is
the direct sum of its parts in the individual blocks. Such spaces
are preserved by the exponential scaling after extension of scalars.
Give row \(i\) weight
\[
                  \alpha_i=1+\beta_i+\frac1{512}+\frac1{2048U}.
\]
These numbers lie between \(1/2\) and \(2\) and have sum less than
\(U\) by \eqref{eq:lift}. We shall ask the \(i\)-th component of
\(\Psi(w)P(w)\) to vanish to order \(\floor{\alpha_i M}\) at
zero, for a column \(P\) of polynomials of degree below \(M\).
The baseline \(1\) will pay for clearing factorial denominators,
and the \(1/512\) leaves a margin for differentiation.

Consider polynomial columns with coefficients in \(S\).
Let \(\omega(S)\) be the largest total weight of a basis chosen
from the rows of \(G_0\) restricted to \(S\). Put
\[
                 d(S)=\dim S-\omega(S),\qquad
                 \Delta=\max_{S\ {\rm split}} d(S).
\]
The quantity \(M d(S)\) estimates the number of free coefficients
left after imposing the vanishing conditions. This use of an
extremal subspace is related to the maximal slope construction of
Chudnovsky, Fischler and Rivoal \cite[\S3.2, Lemma~3.6]{CFR}.
We maximize a difference so that the dimension of the whole
solution space can be used.

The maximum is positive by taking the full space. All deficits
are multiples of \(1/(2048U)\) in a bounded interval. We claim
that there is a unique maximizing split space \(S_*\).
Indeed, order the rows by decreasing weight and keep each row
that increases the rank. This attains every initial rank and
therefore maximizes the weight. Writing \(r_j(S)\) for the rank
on \(S\) of the first \(j\) rows in this order, we get
\[
         \omega(S)=\sum_{j=1}^U(\alpha_j-\alpha_{j+1})r_j(S),
                       \qquad \alpha_{U+1}=0 ,
\]
where the weights have been reordered as well.
For a linear map the image of an intersection lies in the
intersection of the images. The dimension formula thus gives
\(r_j(S+S')+r_j(S\cap S')\le r_j(S)+r_j(S')\).
It follows that sums and intersections of maximizers are maximizers.
Finally, equal deficits imply equal dimensions. Removing the common
perturbation \(1/(2048U)\) makes the deficits multiples of
\(1/1024\) and changes their difference by at most \(1/2048\).
Hence both the unperturbed difference and the dimension difference
vanish. Applying this to the sum of two maximizers proves uniqueness.

\subsection{A determinant that counts polynomial solutions}\label{sec:det}

Let \(\mathcal P_M\) consist of all \(P\in\Q[w]^U\) of degree
less than \(M\) satisfying
\begin{equation}\label{eq:order}
              \ord_0(\Psi P)_i\ge\floor{\alpha_iM}
                         \quad(1\le i\le U).
\end{equation}
Then \(\dim_\Q\mathcal P_M\ge M\Delta\). In fact restrict the
coefficients to \(S_*\) and impose only the greedy basis rows.
An omitted row is a constant linear combination of earlier
retained rows on \(S_*\), and the same combination holds after
scaling since \(S_*\) is split. The retained rows therefore impose
all the conditions with at most \(M\omega(S_*)\) equations.

We need a converse for spaces of solutions. The derivative
argument below is a constant diagonal instance of the method of
multiplicity estimates for differential systems, as in
Fischler \cite[\S3]{Fischler}. The extra saving in the degree of
the determinant records how many solutions we started with.
With nearly \(M\Delta\) independent solutions, we recover the
same split space as for the full system and span it at \(w=1\)
using few derivatives. Each derivative costs some of the
vanishing at zero.

\begin{lemma}\label{lem:dimension}
Let \(V\subseteq\mathcal P_M\) be a nonzero rational space of
dimension \(v\). Let \(S\) be the span of the separate block
projections of all coefficient columns of its elements. Then
\[
                         v\le Md(S)+2U^2 .
\]
With \(\nabla=\dd/\dd w+\Lambda\), the columns
\[
      (\nabla^jP)(1),\qquad P\in V,\qquad
                  0\le j\le U+Md(S)-v+2U^2
\]
span \(S\) over \(\Q\). In the spanning assertion it suffices to
use any rational generating set of \(V\).
\end{lemma}

\begin{proof}
Write \(r=\dim S\). We first show that the columns from
\(\nabla^j V\), \(0\le j<r\), span \(S\) over \(\Q(w)\).
Consider the accumulating spans as \(j\) increases. If an
increment vanishes, the product rule makes the span stable
under \(\nabla\), even for rational function coefficients.
It then contains all higher iterates of the original columns.
On polynomial columns of degree below \(M\), the block with
diagonal value \(-l\) is killed by \((\nabla+l)^M\).
By the Chinese remainder theorem for these pairwise coprime
polynomials, the block projections are polynomials in
\(\nabla\) on that finite-dimensional space. After projection
we can differentiate within a block by applying \(\nabla+l\).
Recover the top coefficient by differentiation, subtract its
monomial and continue downwards. Thus the stable span contains
every projected coefficient. Since the first span has dimension
at least one, \(r\) stages suffice.

We next choose some of the columns before completing a basis
with derivatives. The purpose of this choice is to save at least
\(v\) degrees in the determinant. For \(0\le i<M\), let \(E_i\)
be the image of the coefficient of \(w^i\) on the polynomials
of \(V\) of degree at most \(i\). By successive differences of
dimensions, \(\sum_i\dim E_i=v\). Scan \(i\) in increasing order.
Whenever a vector from \(E_i\) enlarges the cumulative span,
keep it and lift it to a polynomial in \(V\) of degree \(i\).
The kept leading vectors are independent, so the columns are
independent over \(\Q(w)\), by clearing denominators and comparing
highest terms. Their total saving satisfies
\[
    \sum_{\text{kept }P}(M-\deg P)
      =\sum_{i=0}^{M-1}\dim(E_0+\cdots+E_i)\ \ge v .
\]
Indeed a leading vector first kept at degree \(i\) is counted
at each of the \(M-i\) subsequent stages including its own.

Complete the columns to a basis from the first \(r\) stages
above. In a fixed basis of \(S\) respecting the blocks, its
determinant \(W_0(w)\) is nonzero and has degree at most \(rM-v\).
Apply to the columns the greedy row basis of \(\Psi(w)|_S\).
The determinant is multiplied by a nonzero constant times an
exponential, so its orders at zero and one are unchanged.
Since \(\Psi\nabla^jP=(\Psi P)^{(j)}\), each selected row
loses at most \(r-1\) vanishing orders through differentiation
and less than one through rounding. Consequently
\[
 \ord_0 W_0\ge M\omega(S)-2U^2,\qquad
 \ord_1 W_0\le Md(S)-v+2U^2 .
\]
The second inequality uses the degree bound on the polynomial
\(W_0\). Nonnegativity of its order at one proves the first claim.

Differentiate the transformed determinant exactly \(\ord_1 W_0\)
times at one. Some term of the product rule is a nonzero
determinant. Its columns are evaluations of higher derivatives,
with the common invertible row map removed by the same identity.
They span \(S\) and use orders at most \(r-1+\ord_1 W_0\).
All combinations of the original generators in \(V\) are over
constants, proving the last assertion as well.
\end{proof}

\section{Small integer vectors and exact orthogonality}\label{sec:small}

We use Lemma~\ref{lem:dimension} twice. Put
\[
           M_0=2^{16}U^3,\qquad \varepsilon=\frac1{32768U}.
\]
Whenever \(M\ge M_0\), a subspace \(V\subseteq\mathcal P_M\)
of dimension \(v\ge(\Delta-\varepsilon)M\) has split coefficient
span exactly \(S_*\). Indeed the lemma gives
\[
 d(S)\ge\Delta-\varepsilon-2U^2/M>
                           \Delta-\frac1{2048U}.
\]
The gap between distinct deficits and uniqueness of the maximizer
give the assertion. In particular it holds for the full kernel
at \(M_0\).

\subsection{A row of bounded height}

Use the factorial basis for the polynomial coefficients, as in
the Pad\'e constructions of Zudilin \cite[Lemma~1.1]{Zudilin}
and Fischler and Rivoal \cite[Lemma~2]{FR}. Write
\(P(w)=\sum_{q<M}P_q w^q/q!\).
The equations \eqref{eq:order} on the \(UM\) unknowns are integral.
For derivative order \(l<\floor{\alpha_i M}\), the coefficient
on coordinate \(j\) of \(P_q\) is
\[
       (G_0)_{ij}\binom lq\Lambda_{jj}^{\,l-q}\quad(q\le l)
\]
and is zero for \(q>l\). Let \(E_M\) be the maximum absolute
entry or one, whichever is larger. Since \(U\ge513\) and \(l<2M\),
\begin{align*}
 \log E_M&\le U^2B_0+2M\log(2U)\le U^2(B_0+M),\\
 \log(3UM E_M)&\le 2U^2(B_0+M).
\end{align*}
At \(M_0\le U^8\) there are at most \(U^9\) unknowns. Choose a
nonzero integral solution by rank minors. Its logarithmic height
is at most
\[
               U^9\cdot2U^2(B_0+U^8)
                    \le4U^{19}B_0\le U^{20}B_0 .
\]
Take a nonzero block of one coefficient \(P_q\) as the column
\(c\in\Z^R\). Padded with zeros in the other blocks, it belongs
to \(S_*\). The change of polynomial basis only rescales each
coefficient column. It remains to prove that \(z_*\) is orthogonal
to \(S_*\).

\subsection{Many small solutions at a larger order}

For \(M\ge M_0\), retain an independent subsystem of
\(p_0=UM-\dim\mathcal P_M\) equations. Let \(L_0\) be the least
positive integer with
\[
           \log(L_0+1)\ge(U/\varepsilon)\log(3UM E_M).
\]
Then
\(\log L_0\le65536 U^4(B_0+M)\le U^9(B_0+M)\).
Map the integer cube \([0,L_0]^{UM}\) by these equations.
There are at most \((3UM E_M(L_0+1))^{p_0}\) images.
Take a largest fiber and subtract one of its points from all
the others. These differences solve the equations and have
coordinates of absolute value at most \(L_0\).

If their span \(V\) has dimension \(v\), the fiber projects
injectively onto some \(v\) coordinates, by choosing independent
coordinate functionals on \(V\). Thus the fiber has at most
\((L_0+1)^v\) points. Comparing the two counts gives
\[
 v\ge UM-p_0-\frac{p_0\log(3UM E_M)}{\log(L_0+1)}
                   \ge(\Delta-\varepsilon)M .
\]
We need the dimension here for two reasons. It fixes the split
span as \(S_*\), and in Lemma~\ref{lem:dimension} it reduces the
number of derivatives needed to \(U+\varepsilon M+2U^2\).
For \(M\ge2^{17}U^3\) this is at most \(2\varepsilon M\).
The polynomials that save degrees in the determinant might
have large coefficients. The last assertion of that lemma
allows us to use the original small differences in all the
following estimates.

\subsection{Evaluating at one}

For one of these small generators \(P\), the derivative of
order \(q\) of \((\Psi P)_i\) at zero has modulus at most
\(U\exp(U^2B_0)L_0(1+U)^q\) by the binomial formula.
Set \(h_i=\floor{\alpha_iM}\ge M/3\) and take \(M\ge2^{17}U^3\).
The first \(h_i\) Taylor terms vanish. Successive terms of the
majorant below have ratio at most \(1/2\). Thus
\begin{align*}
 \sup_{|w|\le2}|(\Psi P)_i(w)|
 &\le U\exp(U^2B_0)L_0\sum_{q\ge h_i}\frac{(2U+2)^q}{q!}\\
 &\le 2U\exp(U^2B_0)L_0\left(\frac{(2U+2)e}{h_i}\right)^{h_i}.
\end{align*}
Using \(h_i\le2M\) and \(h_i\ge\alpha_i M-1\), the logarithm
of the last power is at most
\(-\alpha_i M\log M+\log M+2M\log(6e(U+1))\).
Consequently
\[
       \log\sup_{|w|\le2}|(\Psi P)_i(w)|
          \le-\alpha_i M\log M+U^{10}(B_0+M).
\]
In particular the cost of \(B_0\) enters additively with \(M\).

The columns \(y=(M-1)!(\nabla^jP)(1)\) are integral.
For \(0\le j\le 2\varepsilon M\), apply Cauchy's estimate on
the circle of radius one about \(1\). Since
\(\Psi\nabla^jP=(\Psi P)^{(j)}\), the additional factor is at
most \((M-1)!\,j!\). We obtain
\begin{equation}\label{eq:cauchy}
     \log|(\Psi(1)y)_i|
       \le(1-\alpha_i+2\varepsilon)M\log M+U^{10}(B_0+M).
\end{equation}

Choose the largest integer \(M\) with \(M\log M\le T\).
For \(T\ge B_0\exp(U^{16})\) we have
\[
  2^{17}U^3\le\sqrt T\le M\le 2T/\log T,\qquad
               T-M\log M\le2\log T .
\]
The lower bound follows by testing \(\ceil{\sqrt T}\), and
the upper bound then follows from \(\log M\ge\frac12\log T\).
The last error in \eqref{eq:cauchy} is at most
\((U^{10}\exp(-U^{16})+2/U^6)T\le3T/U^6\).
Rounding \(M\log M\) to \(T\) costs at most \(T/U^6\), since
\(|1-\alpha_i+2\varepsilon|<1\) and \(2\log T\le T/U^6\).
Now
\[
       1-\alpha_i+2\varepsilon+4/U^6
                              <-\beta_i-1/1024.
\]
Substitution into \eqref{eq:pair} gives
\(|z_*^{\mathsf T}y|\le U\exp(U-T/1024)<1\).
The integer pairing vanishes. These \(y\) span \(S_*\), so
the padded column chosen at order \(M_0\) is orthogonal to
\(z_*\). This is \(c^{\mathsf T}z=0\), proving
Lemma~\ref{lem:arith} and completing the proofs of the theorems.

\section{How many digits would have to change?}\label{sec:edits}

The prefix estimates have a consequence that a count over the
entire expansion would not give. To change a digit sequence with
few blocks into the digits of \(e\), errors must keep accumulating
even if we choose a different comparison word at each length.
The same holds throughout Theorem~\ref{thm:general}.

\begin{corollary}\label{cor:edits}
Let \(\xi\) be as in Theorem~\ref{thm:general} and fix \(C_0\ge1\).
Let \(w\) be any word of length \(P_0\) in base \(b\) with at most
\(C_0n\) different length-\(n\) blocks for every \(1\le n\le P_0\).
For \(P_0\) sufficiently large in terms of \(P\) and \(C_0\),
the number of positions where \(w\) differs from the first \(P_0\)
fractional digits of \(\xi\) is
\(\gg_P\log P_0\log\log P_0\), uniformly in \(b\).
For \(e\) the implied constant is absolute.
\end{corollary}
\begin{proof}
Write \(D=15s\), \(A=A_P\) in Theorem~\ref{thm:general}.
For \(e\) we may take \(D=32\), \(A=96\,000\) by \eqref{eq:32}.
Set \(q=8D\). Consider the disjoint intervals of digit positions
\((X/q,X]\), numbering from one, with \(X=q^j\le P_0\). Set
\[
 C=\floor{\frac{\log\log X}{2A}},\qquad
 n=\floor{\frac{X}{DC}} .
\]
For large \(j\) we have \(\log n\sim\log X\) and
\(\exp(AC)\le\sqrt{\log X}\), so there are more than \(Cn\)
blocks in the first \(DCn\le X\) digits.
Discarding starts at most \(X/q\) loses at most \(X/q\le Cn/4\)
different blocks, since \(Cn\ge X/D-C\).
For \(C\ge4C_0\), at least \(Cn/2\) different blocks in the
interval are absent from \(w\). Each must contain a differing
position, and one such position is in at most \(n\) windows.
Hence there are at least \(C/2\) differences in this interval.
The last half of the indices \(j\) supply \(\gg_P\log P_0\)
disjoint intervals, each with \(C\gg_P\log\log P_0\). Summing
proves the claim.
\end{proof}

\clearpage
\section*{Verification}\label{sec:verification}

From the root of the accompanying verification archive run
\texttt{python3 checks/check.py}. For the opening example the
program sums the series for \(e\) through \(1/30\,000!\).
The omitted tail is positive and less than \(1/30\,000!\), by
geometric comparison. The two rational endpoints give the same
first \(110\,000\) decimal places. Scanning those digits gives
\(1769\) at positions \(102\,124\) through \(102\,127\) as the
last new four-digit block.

The theorems use no numerical assumption about the digits of \(e\).
The program also checks the first-occurrence injection and the copying construction on finite
binary and ternary words, both parameter choices of
Theorem~\ref{thm:prefix}, and the rational inequalities in the
weighted estimate. It tests the rank calculations in small
examples, including cases where the individual coefficient
matrices of a polynomial are singular or an inclusion acquires a
kernel after projection. The archive's \texttt{checks/README.md}
gives the ranges and dependencies.

An independent AI review of the first draft of 23 December 2026
covered the mathematics and exposition. This revision strengthens
the bounds in Theorems~\ref{thm:e}--\ref{thm:general} and extends
Corollary~\ref{cor:edits}. No formal verification was performed.

\end{document}